\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.05in,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs,array,xcolor,fancyhdr}
\definecolor{pine}{HTML}{006962}
\usepackage[colorlinks,linkcolor=pine,citecolor=pine,urlcolor=pine]{hyperref}
\hypersetup{pdftitle={Induced configurations of PG(3,3) in a projective plane of order twelve},pdfauthor={Jack Koch}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\PG}{\mathrm{PG}}
\newcommand{\AG}{\mathrm{AG}}
\newcommand{\F}{\mathbb F_3}
\newcommand{\Pspace}{\mathcal P}
\newcommand{\pencil}{\mathcal L}

\begin{document}
\thispagestyle{plain}
\noindent{\small\sffamily\color{pine}FINITE GEOMETRY\hfill RESEARCH ARTICLE}
\par\noindent{\color{pine}\rule{\linewidth}{0.8pt}}\par\medskip
\noindent{\LARGE\bfseries Induced configurations of \(\PG(3,3)\)\\
in a projective plane of order twelve\par}
\medskip
\noindent{\large Jack Koch}\par\smallskip
\noindent{\small December 29, 2026}
\begin{abstract}
We prove that at most 27 points of ternary projective three-space can be
embedded in an order-twelve projective plane with collinearity of triples
preserved and reflected. The bound is 26 when twelve of the points are
coplanar and 25 when the set contains a whole source plane or its image
lies in a maximal arc of degree four. Every 27-point image meets each
order-three subplane in at most nine points, and every 26-point image
meets each such subplane in at most ten. The proofs combine a ternary
quadratic identity for the multiplicities of pencils with exact
enumerations of partitions at exterior points. The final arc calculation
requires simultaneous compatibility with two chosen resolutions.
\end{abstract}

\section{Introduction}
Bruck \cite{bruck} asked whether the point-line geometry of \(\PG(3,q)\) can be extended
to a projective plane of order \(q(q+1)\). The case \(q=3\) was ruled out by
Prince \cite{prince99}, who corrected the coverage of the earlier
Hall--Roth search. Tomar \cite[Theorem B(b)]{tomar} excluded a maximal
three-arc with affine geometry \(\AG(3,3)\) in an order-twelve plane and
proved that a line of an order-three subplane in the associated maximal
four-arc lies in at most two such subplanes. A public computation
investigates the number of whole subplanes in that arc \cite{oma}.
We ask how much
of the ternary space can occur when some of its points are omitted.
The order-twelve existence question remains open
\cite{aki23,tomar,erdos723}.

An \emph{induced embedding} of a point set \(S\subseteq\PG(3,3)\) is an
injection \(f\) such that distinct \(x,y,z\in S\) are collinear exactly
when \(f(x),f(y),f(z)\) are collinear. All maximal arcs below are nonempty
sets meeting every line in zero or the stated degree of points.

\begin{theorem}\label{thm:main}
Let \(\Pi\) be a projective plane of order twelve and let
\(f:S\hookrightarrow\Pi\) be an induced embedding of a subset of
\(\PG(3,3)\).
\begin{enumerate}
\item \(|S|\le27\).
\item If a source plane contains at least twelve points of \(S\), then
\(|S|\le26\).
\item If \(S\) contains a whole source plane, or \(f(S)\) is contained in
a maximal four-arc, then \(|S|\le25\).
\item If \(|S|=27\), then \(|f(S)\cap V|\le9\) for each order-three
subplane \(V\) of \(\Pi\). If \(|S|=26\), the corresponding bound is ten.
\end{enumerate}
\end{theorem}

The proof gives a list of
27 necessary source types at size 27, with no construction at that size.
Coordinates are used only in the source. We first exclude sets of
size 28 or more, then treat sets containing a whole source plane.
These exclusions allow the further census at size 27, which in turn
supplies the starting point for the maximal-arc and target-subplane
bounds. Appendix~\ref{sec:verify} maps each finite assertion to its
computational input and replay. The known affine obstruction is stated
in Lemma~\ref{lem:affine}. Appendix~\ref{app:affine} describes the
alternative computation in the companion archive.

\section{Line assignments and exterior partitions}\label{sec:tools}
Write \(\Pspace=\PG(3,3)\), \(X=\Pspace\setminus S\), and identify \(S\)
with its image where the ambient plane is understood. The source
has 40 points, 40 planes and 130 lines, with four points on a line
and thirteen lines at a point. The target has 157 points and 157
lines, with thirteen points on a line and thirteen lines at a point.
A \emph{trace} is a line's intersection with the visible set under
discussion. The traces of size at least two in the two spaces agree by
inducedness. In both spaces the other lines through each visible point
have singleton traces. Match these by visible point, then assign empty
source lines injectively among the empty ambient lines. This produces an
assignment of all 130 source lines to distinct ambient lines with matching
traces. Its 27 unassigned lines all miss \(S\). We call points outside
the visible set exterior.

\begin{lemma}[Affine obstruction, Tomar]\label{lem:affine}
An induced embedding cannot contain the 27 affine points off any source
plane.
\end{lemma}
\begin{proof}
The 117 affine line triples already use all thirteen ambient lines at
each embedded affine point. Thus any line meeting those points meets them
in three, and the resulting maximal three-arc has secant geometry
\(\AG(3,3)\). Apply \cite[Theorem B(b)]{tomar}.
\end{proof}

For \(x\in X\), let \(F_x\) be the thirteen assigned lines originally
through \(x\). Write \(c_x(p)\) for the number of these lines through an
ambient point \(p\). Their traces partition \(S\) with empty traces
allowed. We say that \(x\) can be restored if the embedding extends to
\(S\cup\{x\}\).

\begin{lemma}[Restoration and the quadratic test]\label{lem:pencils}
Fix a line assignment and put
\[
 C_X=\left\{u\in\F^X:\ \,\sum_{x\in X}u_xv_xv_x^\mathsf{T}=0\right\},
\]
where \(v_x\) is a nonzero vector representing \(x\). For every ambient
point \(p\), the vector \((c_x(p)-1)_{x\in X}\) reduced modulo three lies
in \(C_X\). The following properties hold.
\begin{enumerate}
\item If twelve or more lines of \(F_x\) concur, \(x\) can be restored at
their center.
\item If coordinate \(x\) vanishes identically on \(C_X\), then \(F_x\) is
a full ambient pencil.
\item If distinct coordinates \(x,y\) satisfy \(u_x+u_y=0\) on \(C_X\),
then \(F_x\uplus F_y\) is the multiset union of full pencils at two
distinct exterior points. If \(x\) has two such partners, \(x\) can be
restored.
\end{enumerate}
\end{lemma}
\begin{proof}
At a visible point \(c_x=1\) for every \(x\). At an exterior point lift the
\(j\) incident assigned lines back to \(\Pspace\). Each visible point
occurs once. If \(h\) of the lifted lines lie in a given source plane \(H\),
then
\[
 \sum_{x\in X}(c_x-1)=4j-40,\qquad
 \sum_{x\in X\cap H}(c_x-1)=j+3h-13.
\]
The difference vanishes modulo three. The square of a linear form defining
\(H\) is the indicator of its complement. Polarization now gives the
matrix identity, since two is invertible in \(\F\).

If twelve lines of \(F_x\) concur at \(p\), this point is exterior.
In the case of exactly twelve, the off-pencil line and the missing
line of \(\pencil_p\) have identical traces because each full family
partitions \(S\). This common trace has size at most one. Swap the two
assignments if both lines are assigned, and replace the off-pencil line
if the other is unassigned. The resulting assignment has
\(F_x=\pencil_p\), so adjoining \(p\) as \(x\) has exactly the source
incidences with the visible pairs.

A zero coordinate means every \(c_x\equiv1\pmod3\). The thirteen lines
cover all 157 points. After counting the first line, each further line
must add all twelve of its possible new points. It must therefore meet
any two preceding lines at their common point. This gives concurrence.

For the third part call \(x,y\) \emph{opposite}. The two line families
share just the assigned line of \(xy\). Put \(m(p)=c_x(p)+c_y(p)\).
Then \(m\equiv2\pmod3\) and \(m\le14\). Counting 26 line copies
and their ordered intersections, including the duplicated line, gives
\[
 \sum_p m(p)=338,\qquad
 \sum_p m(p)(m(p)-1)=26\cdot25+2(13-1)=674.
\]
Thus \(t=(m-2)/3\) lies in \(\{0,\ldots,4\}\), with \(\sum t=8\)
and \(\sum t^2=32\). Equality in \(t^2\le4t\) forces two positions
with \(m=14\). They lie on the duplicated line and account for all 24
other lines, proving the multiset identity. For two opposite pairs
sharing \(x\), their center pairs cannot be disjoint because at most
four joins go between two disjoint pairs and thirteen lines of \(F_x\)
would be common. They cannot be identical, by cancellation of \(F_x\).
If the pairs are \(\{p,q\},\{p,r\}\), then the thirteen lines of \(F_x\)
must go through \(p\) with at most the exception \(qr\). Apply the first part.
\end{proof}

\begin{lemma}[A maximal four-arc from an assignment]\label{lem:arc}
If a homogeneous quadratic equals one on \(X\), the union of the
points on no unassigned line is a maximal four-arc \(K\) containing
\(S\). The assigned lines are precisely the secants of \(K\).
\end{lemma}
\begin{proof}
Evaluation of the quadratic on \(X\) annihilates \(C_X\), hence
\(\sum_x(c_x-1)\equiv0\pmod3\). The first count in the proof of
Lemma~\ref{lem:pencils} gives \(j\equiv1\pmod3\), also true on \(S\).
The unassigned multiplicity \(s=13-j\) is divisible by three and
\[
 \sum_{p\in\Pi}s(p)(s(p)-3)=27\cdot26-2\cdot27\cdot13=0.
\]
Each term is nonnegative, so \(s\) is zero or three. Exactly 117
points have \(s=3\). An assigned line meets the 27 unassigned lines at
nine such points, and therefore has four points of \(K\). The unassigned
lines miss \(K\) by definition.
\end{proof}

A whole visible plane satisfies the hypothesis of Lemma~\ref{lem:arc}
by squaring its defining form. Independent of how a maximal four-arc
arises, its point count is \(1+13\cdot3=40\), its secant count is
\(40\cdot13/4=130\), and there are ten secants at an outside point.
In particular, if \(m\) secants miss a visible subset of \(K\), the
secants through an outside point partition the visible subset into
between \(10-m\) and ten nonempty traces.

\subsection{Enumerating partitions and resolutions}\label{sec:cover}
Use exact set partitions of the visible set. At an exterior point all
incident nonempty traces form a partition into at most thirteen parts,
with a tighter interval in the four-arc setting. Each trace of size at
least two names its ambient line uniquely. At a visible point of named
degree \(d\), there are \(13-d\) singleton lines. If this number is one,
the singleton can also be named. One can forget some or all singleton
names, retaining the constraint that singleton parts are available only
at the corresponding points. The resulting list of names in a partition
is a \emph{row}. The named parts determine the remaining singleton
positions. Dropping unnamed identities only enlarges the possibilities.
Enumerate the partitions by choosing an uncovered point and branching
over every allowed part through it contained in the uncovered set.

Fix an \emph{anchor}, a named line with \(k\) visible points. Its \(13-k\)
exterior points give rows containing the anchor. If the anchor already
has four visible points in the arc setting, all nine such points are
outside the arc. After removing the anchor name, the rows must cover
each retained name disjoint from the anchor exactly once, by unique line
intersection. A collection of the prescribed number of such rows is a
\emph{resolution}. In the applications below every reduced row is
nonempty: there are too many visible points off the anchor to cover
using only the permitted singleton parts. The search chooses an uncovered
name, branches over compatible rows using that name, then removes
the names of the chosen row. It accepts precisely at exact coverage
and the prescribed number of rows. A minimum-size branch or a forced
last row changes only the search order.

Full rows of two actual distinct exterior points share at most one
name. If the points may coincide, allow equal full rows as compatible.
For anchors meeting in a visible point their exterior sets are disjoint,
so equality with two common names is excluded as well.
To exclude a first resolution \(R\) it suffices to show that at some
other anchor there is no resolution all of whose rows are compatible
with all of \(R\). For disjoint anchors with full named incidences,
the common point's row is mandatory at both. This follows already from
the compatibility rule whenever that row contains both anchor names.
Testing each other anchor only against the first is a relaxation.
With three pairwise visibly intersecting anchors one may instead list
all resolutions at each and test for a triangle in the three pairwise
compatibility relations. A finite search used for exclusion must finish
every branch needed for the assertion. See Appendix~\ref{sec:verify}.

\subsection{Switching reconstructed centers}\label{sec:switch}
For an opposite pair the two centers are distinct. Their common line is
fixed. Every one of the other 24 lines in the two source pencils is
incident with precisely one center. Put a vertex on each side of a
bipartite graph for each of the twelve noncommon lines on that side.
Join vertices if the corresponding lines meet at a visible point.
Their center assignments must differ, or the lines would have two
intersections. Thus choose a color orientation independently on every
connected component, modulo globally renaming the two centers. Require
twelve noncommon lines per center and check coverage of each pair once
and the prescribed degree bounds. These conditions retain every actual
embedding. The \emph{ordinary} switched table has the original incidence
structure after adding the two deleted points. It is excluded when that
enlarged source subset is already impossible. Indeed the pencil
identity exhausts all lines through the two centers. Agreement of the
nonsingleton traces therefore determines every collinear triple after
restoration. Empty traces away from the common line are isolated in
the component graph. If each center has at most twelve nonempty
noncommon lines, the remaining empty traces fill the two deficits,
giving singleton traces at the enlarged stage.

For several disjoint opposite pairs their center pairs are disjoint,
since their pencil unions have at most four common lines and sharing
a center would force thirteen. Use the product of the independent
component choices, then check pair and degree constraints across the
whole table. If quadratics vanish on the remaining deleted points and
have equal values on the endpoints of each inserted pair, they still
sum to zero on every line of the enlarged table. In the source this
follows by evaluating on \(v,w,v+w,v-w\). Swapping equal values leaves
the line sum unchanged. Consequently the union of supports of these
quadratics has no singleton traces. Each position in the support has
degree thirteen, and all traces have size at most four.

\subsection{Coordinate census convention}\label{sec:census}
Order the 40 representatives in \(\F^4\) with first nonzero coordinate one
lexicographically from zero, and use the mask \(\sum_{i\in T}2^i\) for a
point set \(T\). Generate planes as kernels of linear forms with these
same normalized vectors as coefficients. The distinct intersections of
pairs of planes give the lines, numbered in increasing mask order from
zero. To enumerate deleted sets up to projectivity, start with the empty
set and extend each retained mask by each new point. A proposed
identification is accepted only with an explicit point bijection sending
the augmented set to the retained representative and all 130 lines to
lines. This inductively covers every set. In particular it needs no
assumption that a graph-labeling procedure finds all equivalences.
The counts of retained masks at sizes \(1,\ldots,14\) are
\[
 1,1,2,4,6,12,23,47,94,201,402,807,1505,2659.
\]
A separate check uses the orbit-stabilizer formula. For each mask,
color each point by membership and the multisets of line and plane
intersection sizes through it. Refine by the multisets of triples of
other colors on lines through the point, retaining the old colors.
Every projectivity taking one mask to another preserves these data.
For each compatible pair, including a mask paired with itself, fix
four source points whose vector representatives are a basis.
Try each independent ordered tuple of possible image points and,
after fixing the first scalar, the \(2^3\) signs on the other three
vectors. This exhausts the possible projectivities. Test each map
against membership. No two representatives are equivalent. For each
size \(j\le14\) the sum over representatives of
\(12{,}130{,}560/|\operatorname{Stab}(X)|\) equals \(\binom{40}j\),
where the numerator is \(80\cdot78\cdot72\cdot54/2\), the order of
\(\mathrm{PGL}(4,3)\). This proves coverage independently of the
augmentation procedure.

Compute \(C_X\) by Gaussian elimination on the ten upper-triangular
entries of \(v_xv_x^\mathsf T\). Equivalently, the annihilator of \(C_X\)
is the space of restrictions to \(X\) of homogeneous quadratics.
A coordinate is zero or a pair is opposite exactly when the associated
unit vector or pair sum belongs to this evaluation space. These are
finite operations over \(\F\).

\section{Thirty and twenty-nine points}\label{sec:large}

\subsection{The ten-point cap}
A cap has no collinear triple. A plane of \(\Pspace\) contains at most
four points of a cap. Indeed, among five such points each of the four
lines through any one would contain a second, making every line meet the
five in zero or two. The pencil at any other point would then partition
five points into pairs. For \(x\) in a cap of size ten, project the other
nine points onto the plane of directions at \(x\). Their complement has
size four and meets every line, because four cap directions in a line
would give five cap points in a plane. The complement is itself a line:
otherwise its intersection numbers \(m_i\) for \(i=1,2,3\) satisfy
\(m_2+2m_3=16-13=3\) and \(m_2+3m_3=6\), forcing \(m_2<0\).
This gives a plane tangent to the cap at every deleted point.

Suppose that \(X\) is a ten-cap and the complement embeds. Every source
line has at least two visible points, hence its assignment is unique.
At an exterior point on \(j\) assigned lines, the tangent plane at each
\(x\in X\) gives
\[
 \sum_{x\in X} c_x=4j-30,\qquad c_x\equiv j\pmod3.
\]
There are at least eight lines because they partition thirty visible
points into parts of size at most four. For \(j=8,11\), the second
equation forces at least twenty incidences, more than the first permits.
The possible values are \(j=9,10,12,13\), so \(c_x\) can never be
two or five.

For a fixed \(x\), if \(r<13\) of its lines meet at one point, any
other line of \(F_x\) meets these \(r\) lines at distinct points, all
exterior. Each crossing needs a second nonconcurrent line of \(F_x\)
since multiplicity two is forbidden. This gives \(r\le12-r\).
For \(r=6\), each nonconcurrent line must use all six other
nonconcurrent lines once, so at the crossings on any one of the six
central lines the seven nonconcurrent lines must split into pairs,
impossible. Thus \(F_x\) either concurs or has multiplicities at most
four.

Let \(n_j\) count exterior points on \(j\) assigned lines. The 27
unassigned lines, all exterior, give the point, incidence and ordered
line-pair counts
\[
 \sum n_j=127,\quad
 4n_9+3n_{10}+n_{12}=351,\quad 12n_9+6n_{10}=702 .
\]
So \((n_9,n_{10},n_{12},n_{13})=(a,117-2a,2a,10-a)\).
At points with no fully concurrent family, the two formulas for
\(c_x\) yield contributions \(6,0,18,24\), respectively, to
\(\sum_x\binom{c_x}{2}\): the allowed values of \(c_x\) are
\(0,3\) for \(j=9,12\) and \(1,4\) for \(j=10,13\).
A full center lies at \(j=13\), with multiplicities 13 for one \(x\)
and one for each of the other nine. Its contribution is 78. If \(b\)
counts full centers, counting instead at the ten deleted points gives
\[
 10\binom{13}{2}=240+18a+54b,\qquad a+b\le10 .
\]
It follows that \(a=0\) and \(b=10\). Restoring the ten deleted points
recovers the whole space, contrary to Lemma~\ref{lem:affine}.
No cap classification is needed for this argument.

\subsection{The thirty-point exclusion}
If there is an embedding on at least thirty points, choose one with the
fewest deletions, \(|X|\le10\). The deleted set spans the source, since
otherwise Lemma~\ref{lem:affine} applies. Lemma~\ref{lem:pencils} excludes
zero coordinates and repeated opposition. The census in
Section~\ref{sec:census} gives:
\begin{center}
\begin{tabular}{rrrrrr}\toprule
\(|X|\)& Total & Nonspanning & Zero & Repeated & Remaining\\\midrule
1&1&1&0&0&0\\
2&1&1&0&0&0\\
3&2&2&0&0&0\\
4&4&3&1&0&0\\
5&6&3&3&0&0\\
6&12&4&8&0&0\\
7&23&4&19&0&0\\
8&47&3&41&2&1\\
9&94&3&86&4&1\\
10&201&2&180&15&4\\\bottomrule
\end{tabular}
\end{center}
An independent census instead fixes four independent deleted points at
the coordinate axes and checks 2,391,496 normalized sets through size
ten, allowing repetitions. It confirms all surviving types. The types
are a ten-cap, two skew lines, a three-line star without its center, a
full three-line star, a three-line path, and the set
\[
 X_0=\{0,1,2,4,8,9,10,13,24,32\}.
\]
Here stars and paths use edges of four independent points. A pair of
skew lines can be enlarged to a path by adding a transversal, and
the missing center can be appended to the punctured star. Restriction
of an embedding preserves inducedness. Thus it remains to exclude the
full star, path and \(X_0\).

Coordinates 0 and 10 for \(X_0\) are opposite. Their common source line
is \(\{0,10,11,12\}\). Remove visible points 6 and 12 and insert the
two centers as positions 0 and 10. Each of the four planes on the common
line has a \(3\)-by-\(3\) grid off the line, formed by the noncommon
pencil lines at the two deleted positions. In each of three such planes,
the visible grid is \(K_{3,3}\) with one edge removed when its points are
viewed as intersections of pencil lines. Connectedness forces all three
lines on each side to go to the same center. Each such plane can be
switched independently. In the plane with first coordinate zero, the
three visible grid positions after removal are 3, 5 and 7, one on each
row and column. The resulting traces connect each center to all three
positions by pair lines, regardless of the matching. The common line
gives the triple with 11. All other incidences follow the source lines,
since the inserted centers have full pencils. This gives eight tables
using the visible set complementary to
\(\{1,2,4,6,8,9,12,13,24,32\}\), with the eight switches just described.

The eight tables and the star and path tables each have 27 pairs, 64
triples and 36 quadruples. The visible degree is thirteen at each point,
so every ambient line not named is empty. A four-point anchor has
\(127-1-4\cdot12=78\) disjoint names, to be partitioned into nine
rows that each cover the 26 visible points off the anchor in at most
twelve parts. Use three pairwise intersecting four-point anchors and
the triangle test of Section~\ref{sec:cover}. The first resolution
counts are 156,030 for the star, 199,297 for the path and for switches
0 and 7. These cases have positive pair relations but no triangle.
The pair relations are empty for switches 1, 2, 5 and 6. There is no
first resolution in switches 3 and 4. Root choices and
transcripts are given in Appendix~\ref{sec:verify}. All thirty-point
cases are excluded.

\subsection{Twenty-nine points and integer incidence certificates}
For eleven deletions there are 402 masks. Exclude one coplanar case,
350 zero-coordinate cases and 43 repeated-opposition cases using the
thirty-point bound. Four of the eight remaining have an opposite pair.
For each, choose the pair recorded in the census. The quadratics
vanishing on the other nine deleted points have dimension three by
direct evaluation, take equal values on the two opposite positions,
and have union of supports of size thirty. The equality of values
follows by pairing their evaluations with a member of \(C_X\) nonzero
on the opposite coordinates. Switching and then retaining this support
gives a 30-position table by Section~\ref{sec:switch}. The four
component counts are \(6,6,5,4\), with \(32,32,16,8\) assignments
respectively and eight distinct tables apiece. Comparison by explicit
point bijections to the earlier tables and to each other leaves five
additional tables. Two have an empty anchor domain and three an empty
compatibility relation for a pair of visibly intersecting anchors.
An independent enumeration checks all \(\binom{23}{11}=1{,}352{,}078\)
possible colorings with one line fixed, and recovers the same cover
exclusions.

The last four deleted masks have eight deleted points in the first
coordinate plane and three deleted points on an affine line. Their
singleton traces cannot be dropped from the partition constraints.
Let \(I\) be the names of the nontrivial traces \(D_i\). At an exterior
point let \(J\subseteq I\) be its incident names. The uncovered set
\(B=S\setminus\bigcup_{i\in J}D_i\) must admit a singleton at every
point, and \(s=13-|J|-|B|\ge0\) counts empty slots. For a deleted
point \(x\) define
\[
 M_x(J)=\#\{i\in J:x\in i\}
 +\#\{y\in B:(xy)\cap S=\{y\}\}
 +\min\bigl(s,\#\{i:x\in i,\ D_i=\varnothing\}\bigr).
\]
In the final term \(i\) ranges over the 130 source lines. The
singleton assignments can be made separately at their visible
endpoints, and the empty slots can be assigned independently.
Thus \(M_x(J)\) is achievable at the chosen exterior point. The
restoration lemma forces \(M_x(J)\le11\) for every \(x\), since a
restoration would embed thirty points.

For each integer vector \(y\) with coordinates indexed by a constant,
the names, and unordered pairs of disjoint names, put
\[
 \begin{aligned}
 v_y(J)&=y_*+\sum_{i\in J} y_i+\sum_{i<j,\ i,j\in J} y_{ij},\\
 b_y&=128y_*+\sum_{i\in I}(13-|D_i|)y_i
        +\sum_{i<j,\ D_i\cap D_j=\varnothing}y_{ij}.
 \end{aligned}
\]
Summing over exterior points gives \(\sum v_y(J)=b_y\). The constant
counts the points, the name sum counts exterior incidences, and each
disjoint pair meets at exactly one exterior point. Start with all
partitions permitted by the restoration bound. Check \(v_y\ge0\)
over the entire current list. A negative \(b_y\) is an immediate
contradiction. For \(b_y\ge0\), delete every partition with \(v_y>b_y\),
since even a single occurrence would overrun the sum. Each next
certificate applies to the remaining list. Verification uses only
integer arithmetic and exhaustive generation of the partitions.
\begin{center}
\begin{tabular}{rrrrr}\toprule
Deleted mask & Partitions & Vectors & Enter last step & Last \(b_y\)\\\midrule
4311756567&64,717&1&64,706&\(-999124\)\\
4311754047&67,984&1&67,973&\(-998768\)\\
2238839&48,813&42&20,871&\(-999235\)\\
4311757215&80,797&8&18,483&\(-999192\)\\\bottomrule
\end{tabular}
\end{center}
Eleven partitions per mask were eliminated by restoration. The
minimum of each certificate on its current list is zero. The last
vectors for the multistep cases need the intermediate deletions.
Full integer checks by two implementations eliminate the four cases.
This proves \(|S|\le28\) without any source-plane hypothesis.

\section{Exclusion at twenty-eight points}\label{sec:28}
Let \(|S|=28\). The coordinate tests apply because a restoration would
give 29 points. Among 807 masks for twelve deletions, coplanarity, a
zero coordinate and repeated opposition eliminate \(1,577,183\)
respectively. We first reduce the 46 remaining masks to thirteen, then
treat them by geometric type.

\subsection{Simultaneous switches and a tangency test}\label{sec:tangency}
Let \(k\) denote the dimension of quadratics vanishing on \(X\), so
\(k=\dim C_X-2\). An indicator equal to one on an opposite pair and zero
elsewhere on \(X\) is in the evaluation image. After inserting the
centers from \(r\) chosen disjoint pairs, the quadratics equal on the
inserted endpoints and zero on the other deleted points therefore have
dimension \(k+r\). Choose \(r=3-k\) pairs where possible among the
seventeen cases designated in the input, using the smallest union of
supports and breaking ties lexicographically. Apply
Section~\ref{sec:switch} and restrict to the support. The product includes the unswitched
choice in every factor, including products with some or all factors
unswitched, subject to the degree and pair checks. The 1,120 distinct
tables within these cases reduce to 181 by explicitly checked block
bijections. Every point in the support has thirteen nontrivial blocks.
The visibly intersecting three-anchor test gives:
\begin{center}
\begin{tabular}{rrrrr}\toprule
Support size & Tables & Empty domain & Empty pair relation & No triangle\\\midrule
30&34&4&28&2\\
31&107&81&25&1\\
32&40&29&10&1\\\bottomrule
\end{tabular}
\end{center}

For the second test, suppose a deleted \(x\) satisfies
\(\sum_{z\in X}u_z=u_x\) on \(C_X\). Let \(\mathcal B\) be the
40 lines given by \(F_x\) and the unassigned lines, and let
\(\mathcal C\) be the other 117 lines. At a point on \(j\) assigned
lines, the multiplicity \(m=13-j+c_x\) of \(\mathcal B\) is
one modulo three by Lemma~\ref{lem:pencils}, and \(m=1\) at the visible
points. Call every point of multiplicity one a tangency. With
\(t=(m-1)/3\), the 157 points, \(40\cdot13\) incidences and
\(40\cdot39\) ordered pairs give
\[
 \sum t=121,\qquad \sum t^2=133,\qquad
 h_7+3h_{10}+6h_{13}=6 ,
\]
where \(h_i\) counts points with multiplicity \(i\). Multiplicity
thirteen would restore \(x\). In fact that pencil's members from
\(F_x\) already cover \(S\), since the others are unassigned. The
missing members of \(F_x\) are empty and can be reassigned to the
unused lines in that pencil.

On any line of \(\mathcal B\) the sum of \(m-1\) is 39. Hence
the count of tangencies on it is
\(\sum_{m\ge7}(m-4)/3\). In particular this sum bounds its visible
trace size. Assume at least four lines of \(F_x\) carry triples.
Six points of multiplicity seven would have to supply at least
\(\sum_\ell\binom{|\ell\cap S|}{2}>15\) pairs, since
\(\binom d2\ge d-1\) with strict inequality at \(d=3\), and
\(|S|=28\) is partitioned by thirteen lines of \(F_x\).
Two points of multiplicity ten can support at most one triple line.
The remaining profile is a ten \(P\) and three sevens \(Q_1,Q_2,Q_3\).
A triple needs \(P\) and a seven or all three sevens. Four triples
therefore force the sevens onto a line \(g\) off \(P\). The triples are
\(g\) and \(PQ_i\). Among the other nine lines of \(F_x\), at most
seven through \(P\) can carry two points each, and the others can
carry at most one each. The remaining sixteen visible positions force
seven pairs at \(P\) and two singletons at sevens.

Of the 29 masks after the simultaneous-switch test, sixteen exhibit
such an \(x\) with four or more triples. Twelve fail the forced trace
profile. In each of the other four, at a seven \(Q_i\) the six
\(\mathcal C\)-lines must partition the visible complement of the two
incident triples and the singleton traces assigned there. All
\(\mathcal C\)-lines are nonempty in these tables. Enumerate the
coverings for every possible pair of triples and singleton choice.
In mask 17256440151 each feasible pencil uses zero singletons, and
in masks 343882736411, 43234910615 and 584400855319 each uses one.
Neither permits the required total of two singleton occurrences at
the three sevens.

\subsection{Three completions inside forced four-arcs}\label{sec:forced28}
The remaining thirteen masks are precisely the three in the following
table, the eight in the witness table of Section~\ref{sec:grid}, and
the two in Section~\ref{sec:last28}. Write \(R=a^2+b^2+c^2+d^2\) in the
coordinates \((a,b,c,d)\). The displayed quadratic equals one on the
deleted set, so Lemma~\ref{lem:arc} gives a maximal four-arc \(K\).
No assigned line is empty: a source line made of four deleted points
would sum to one, contrary to the quadratic line sum. For the first
mask use coordinates where the four vertices of a tetrahedron are
the axes. The deletions are its twelve points of weight two. The
coordinate change has columns
\((0,1,1,0),(0,1,1,2),(0,1,2,0),(1,2,2,1)\).
\begin{center}
\begin{tabular}{rll}\toprule
Mask & Traces of sizes 1, 2, 3, 4 & Quadratic \\\midrule
209871159 & \(16,18,72,24\)& \(2R\) in tetrahedron coordinates \\
8598335319 & \(13,27,63,27\)& \(R+bc+bd+2cd\)\\
413282587 & \(4,54,36,36\)& \(R+ab+cd\)\\\bottomrule
\end{tabular}
\end{center}

At an added point of \(K\setminus S\) the thirteen incident lines
partition \(S\) into thirteen nonempty parts of size at most three.
At an outside point the ten secants give a ten-part partition.
For the tetrahedron all singleton traces are distinct. Among
67,032 inner partitions and 10,692 outer ones, any inner partition
must contain a triple \(A\). It uses twelve of the 93 other lines
disjoint from \(A\). The remaining 81 lines must be covered by nine
outer rows, each contributing nine further names. Test this at every
triple of each inner partition. All but twelve partitions fail, and
the twelve survivors are exactly the source pencils of the twelve
deleted points. They are realized at distinct points of \(K\setminus S\)
if an embedding exists, so the whole space would be recovered.
The alternate check uses 576 verified permutations to reduce nonoriginal
partitions to 171 representatives and checks every one.

In the other two masks keep only the named nontrivial parts of each
partition, calling their list its \emph{signature}. For every
nonoriginal inner signature \(P\), add a point to each named trace
of \(P\) and give its singleton parts new pair names. To build a
possible outer row, take an old outer signature \(Q\). Two common
old names are impossible. One determines the joining line. With
none, the join is an original singleton, so try each common
singleton position separately. The new name records the singleton
used. These rules include every actual outer point. Ignoring the
identities of the remaining singletons is harmless for nonexistence.
We use this insertion test again in Section~\ref{sec:fullplane}.
When both signatures use the singleton at a position with only one
singleton line, the corresponding line must be the join, and this
extra necessary condition can be imposed.

Group the nonoriginal signatures by explicitly verified point and
line permutations, then apply the joint resolution test at
four-point anchors. In mask 8598335319 there are 27,000 inner
signatures and 15,174 outer signatures. The 103 nonoriginal
representatives have twelve empty first domains and 49,032 first
covers eliminated at subsequent anchors. For mask 413282587 the
corresponding counts are 259,200, 29,376, 227, one and 119,220.
Separate generators and solvers verify all 330 exclusions.

All twelve actual inner signatures must therefore be the distinct
original signatures, each with at least nine names. The named
incidences on adjoining these points are recovered. For mask
8598335319 the plane \(a=0\) can be taken at infinity. Its complement
had three omitted affine points, 13, 23 and 33. Each of these three recovered affine points
has just one singleton trace in its pencil, at 5 at infinity.
Their mutual joins cannot be old named lines and must therefore agree
with the line through 5. All other affine triples were already named.
For mask 413282587 the four singleton traces are at one position,
label 2. Each group of three deleted points on a source singleton
line has no common old name pairwise and must be collinear with 2.
The different groups use different lines because a secant contains
only four arc points. This recovers all incidences. In both cases
the 27 affine points now give the forbidden induced affine geometry.
This excludes the three masks.

\subsection{Two grids}\label{sec:grid}
Suppose two of the source planes through a line \(L\) have all nine
points off \(L\) visible. Call them grids. Each grid point has four
grid lines and nine joins to the other grid, accounting for all
thirteen lines. Call the joins between the grids connectors.
At an ambient point outside both grids the numbers of grid lines
incident from the two grids are equal, since the number of connectors
is \(9-3d\) if \(d\) lines from one grid occur there. Two grid lines
meeting outside their grid are in the same parallel class.

Suppose two directions are concurrent in one grid. Their centers,
having \(d=3\), are centers in both. If a remaining class in one grid
did not concur, its three distinct pairwise intersections would be of
type \(d=2\), shared with the remaining two classes of the other grid.
Two intersections use the same class in the other grid. Any two
different pairs from three lines share a line, so the two intersection
points would be on both a first-grid line and a second-grid line.
Thus all four classes concur with the same four centers in both grids.
Any join of two centers avoids the grids. Three centers on a line and
one off it are impossible: a fourth-class line of the first grid meets
that line away from the three centers and must cross a line of the
same class in the second grid there, while those two lines already
share the fourth center. The four centers are collinear or a quadrangle.

With four centers there are \(12\cdot10-4\cdot3=108\) points of
type \(d=1\) and 27 points of type \(d=0\) outside the grids.
A line avoiding the grids and containing \(c\) centers meets the
twelve lines of the first grid at \(12-3c\) points of type one and
has \(1+2c\) points of type zero. If the centers form a quadrangle,
its six sides carry thirty type-zero incidences. At most three are
duplicated, since only opposite sides can intersect outside the
centers. Every type-zero point is on a side. It has nine connectors
and four lines avoiding the grids, at least one of these last four
having no center and no other type-zero point.

Now suppose just two visible points \(A,B\) are on \(L\). They are
two common centers, and every other visible point outside the grids
has type zero by inducedness. A witness \((p,q,r)\) whose joins
\(pq,pr\) meet \(L\) in different deleted positions forces four
distinct center-bearing lines \(pA,pB,pq,pr\) at \(p\) avoiding the
grids. This rules out the quadrangle. Alternatively take four
visible points with no three collinear, all of whose pair joins avoid
the grids. At each vertex these three joins must all have centers,
since any line missing the grids and all centers contains only one
type-zero point. They see disjoint sets of centers. One join contains
two centers because the vertex lies on a side and a centerless line
is required among the four. Thus the three multiplicities are
\(2,1,1\). In particular a diagonal point of the quadrangle,
which sees all four centers on two lines, cannot be such a vertex. The two-center joins form a perfect matching
on distinct quadrangle sides. A cross join cannot use any center of
either side, by uniqueness of a join. Opposite sides leave no center.
Adjacent sides leave just one, which cannot be used by both cross
joins from a single vertex. The following coordinate witnesses give
one of these tests for each of eight masks.
\begin{center}
\begin{tabular}{rrl}\toprule
Deleted mask & Base mask & Witness \\\midrule
2793546007 & 1145044996 & 28, 27, 3 \\
4311754111 & 2244 & 17, 21, 25 \\
4311755135 & 4674 & 16, 19, 27 \\
4311755583 & 1352 & 18, 20, 28 \\
4311759263 & 113 & 14, 15, 23 \\
8606773535 & 113 & 7, 9, 10 \\
25786802455 & 1146884 & 3, 18, 19, 21 \\
103616111903 & 7169 & 5, 6, 9 \\\bottomrule
\end{tabular}
\end{center}

If the four centers are collinear, one grid and the centers form an
order-three subplane \(V\). The other visible points off \(V\)
avoid its extended lines by inducedness. A point is \emph{free}
relative to \(V\) if it is on no extended subplane line.
There are 27 free points, since the thirteen subplane lines each
use nine distinct points off \(V\). A line meeting \(V\) in one
point meets the nine subplane lines missing that point in nine
different external points, leaving three free points. A line
missing \(V\) meets its thirteen lines at thirteen distinct points.
Thus \(V\) and its free points form a maximal four-arc, each secant
meeting \(V\).

Adjoin the two missing centers. At a visible point off \(L\), the
nine source lines skew to \(L\) join the two grids and use nine
connectors. The joins to \(A,B\) are fixed. The other two source
directions must therefore be bijective with the inserted centers.
On any trace with more than one visible point the direction
assignment is constant. If two of these lines at the same new center
coincided, the join of visible points on them would give the same
source line by reflection of collinearity. In particular two unused
directions cannot create an extra nonsingleton trace together.
Enumerate the binary choices on components
linked by visible incidences, modulo the common renaming of the new
centers. Retain the named traces, check degree and pair constraints,
and allow singleton lines wherever the degree requires them.
This gives 144 tables with multiplicity on thirty positions, each
meeting every secant because the subplane is now visible. The
outside rows have ten parts. Eighty-four tables have no first
resolution and all 1,636,389 first covers of the others fail at a
later anchor. The line-based and point-based calculations agree.

\subsection{One visible direction and three skew lines}\label{sec:last28}
Mask 4311757279 has four bases \(L\) of masks \(113,1352,2244,4674\),
with one visible point \(A\) of index \(5,10,11,9\), respectively.
The layer sizes off each base are \(9,9,6,3\). Thus each pair of
grids has one common center. If any pair has a second center, all
four parallel classes concur at distinct centers by the preceding argument.
The six-point layer has a join in each of four directions through
each of its points, as checked from coordinates. These joins avoid
the grids and carry centers, so the four avoiding lines rule out
a quadrangle. With collinear centers, every point of either partial
layer has a join within its layer in a direction other than \(A\).
This join carries a center. If the point lay on the center line
then the join would coincide with that line, forcing source
collinearity with \(A\). Hence all points off the two grids are
either centers or free relative to the completed subplane. Adjoin
three centers. The nine connectors and the join to \(A\) are fixed
at every visible point off \(L\). Label the other three directions
by the three missing centers, with distinct labels at each point
and constancy on shared traces. Up to a global renaming this gives
\(216,216,108,216\) possible tables on 31 positions for the four
bases. Exactly one per base has a nonempty first domain, with
63,666 covers each. All 254,664 covers fail a further anchor.

If none of the four grid pairs has a second center, their grid
multiplicities are at most two at every point off \(S\). Use the
anchor \(\{17,25,36\}\), which requires ten exterior rows.
Keep 120 nonsingleton names and the unique singleton at 11, and
forget the singleton identities at 5, 9 and 10. In the 5,045
candidate partitions through the anchor, 4,799 satisfy all the grid
bounds, with a grid line recognized by its full trace. No ten-row
exact cover of the 84 disjoint names exists. Two implementations
agree and find covers when the grid bound is disabled. This
excludes mask 4311757279 in both alternatives.

The final mask, 554126303519, consists of the three skew lines numbered
0, 47, 121. Its traces have multiplicities \((3,4,36,60,27)\) at
sizes zero through four. The 127 nonempty traces, including the
singletons, are distinct. All can be named. Enumerate the 65,040
partitions into at most thirteen nonempty traces, allowing empty
ambient lines without tracking them. Use the following six anchors.
The last column gives first resolutions left after imposing
compatibility with the indicated anchor.
\begin{center}
\begin{tabular}{rlrrr}\toprule
Line & Visible positions & Rows & Disjoint names & First resolutions \\\midrule
72 & 12, 15, 29, 34 & 1,917 & 78 & 1,359,357 \\
40 & 10, 19, 25, 31 & 1,872 & 78 & 10,834 \\
42 & 11, 20, 27, 31 & 1,872 & 78 & 326 \\
43 & 7, 16, 28, 31 & 1,872 & 78 & 47 \\
44 & 9, 18, 29, 31 & 1,833 & 78 & 19 \\
5 & 5, 9, 10 & 4,235 & 90 & 0 \\\bottomrule
\end{tabular}
\end{center}
The first five anchors require nine rows, and the last requires ten.
Both solvers exhaust the first domain and give the same attrition
counts without using symmetry. This proves the unrestricted bound of
27 in Theorem~\ref{thm:main}.

\section{Sets containing a whole source plane}\label{sec:fullplane}
Suppose all thirteen points of a source plane belong to \(S\).
Its image is an order-three subplane \(V\). Every other visible point
is free relative to \(V\), since every extended subplane line is named
by visible points. Thus the given embedding lies in the maximal
four-arc \(K\) consisting of \(V\) and its free points. All 130 secants
meet \(V\). The line assignment of Lemma~\ref{lem:arc} uses exactly
these lines. In this section a restoration is excluded by the bound
for a larger set containing the full plane. Inserted opposite centers
belong to \(K\) because their full pencils are assigned.

\subsection{A common test for an added point}
An original inner signature, the list of named lines of a deleted
source pencil, forces restoration. Indeed the singleton parts are
the same as in the original pencil. At each such visible point
permute the singleton assignments to match that part to the
required line, then complete the bijection. The points are
distinct across singleton parts, so the permutations can be chosen
independently. The resulting thirteen lines of the pencil give
the required restoration.

To test a nonoriginal signature, use the insertion rules in
Section~\ref{sec:forced28}. Every resulting row determines its old
signature by dropping the new names. If a new name occurs it
specifies the common singleton used. Two actual points cannot share
two names unless they coincide. A row equality is permitted in the
comparison between anchors, and for disjoint anchors the row with
both names is mandatory at both. Each four-point anchor requires
nine rows covering the retained disjoint names. When the added
point must satisfy a rule on one of its parts, test all qualifying
signatures up to explicit symmetries. It suffices that some image of
a chosen representative satisfies the rule, since feasibility of
the full incidence table is invariant under relabeling.

\subsection{Twenty-seven points}
The 1,505 masks at thirteen deletions include 127 for which a full
plane is visible. The coordinate tests exclude 107 of these. In
seventeen of the remaining twenty an opposite pair permits insertion
of two centers. The ordinary table would embed 29 points.
The switches give 131 other tables and 94 representatives under
checked bijections. All fail the ten-part outside partition and
nine-row resolution condition. The three masks without opposition
are listed below.

For the first two, line 93 or line 6, respectively, has a triple
trace, so its fourth arc point gives a necessary insertion.
For the third, thirteen secants have singleton traces, each using
three points of \(K\setminus S\). Among the thirteen unseen points,
some uses at most three singletons. This is the necessary insertion
rule in that case. Dropping original signatures by restoration
and grouping the rest by symmetries preserving the rule gives:
\begin{center}
\begin{tabular}{r r r r r r}\toprule
Mask & Inner signatures & Required & Tested & Empty & First covers\\\midrule
137481169751 & 162,143 & 7,766 & 590 & 21 & 55,254\\
26048737627 & 345,583 & 21,270 & 1,999 & 6 & 386,579\\
137758794071 & 309,231 & 215,449 & 5,545 & 5,277 & 4,425\\\bottomrule
\end{tabular}
\end{center}
The required counts exclude original signatures. The outside
signature counts are 19,694, 22,770 and 15,288, respectively.
All first covers fail further anchors, so no 27-point embedding
can contain a full plane.

\subsection{Twenty-six points}
At fourteen deletions 127 of the 2,659 masks have a full visible
plane. Of those 30 have a zero coordinate and thirteen have repeated
opposition after the zero test. The 71 paired cases give 553 tables
after omitting the designated ordinary assignment, including 21
relabelings of ordinary tables. The 366 representatives have nine
empty first domains, and all 4,134,441 first covers of the remaining
tables fail a further anchor.

Among the thirteen unpaired cases ten have exactly one full plane
and three have two. Choose a mandatory insertion by using the
fourth point of a secant carrying a triple, or by averaging the
number of singleton parts used at the fourteen unseen points.
If there are \(e\) singleton lines then the total is \(3e\),
giving both a lower and an upper rule for some point. The
chosen rules and representatives are recorded for each input
in Appendix~\ref{sec:verify}. For the ten one-plane masks and one
of the two-plane masks, 138,423 required insertions have 7,744
empty first domains and 6,732,855 first covers, all excluded.
Any initially truncated primary calculation is replaced by a
completed exclusion.

For the remaining masks 137482218327 and 26048868699 the
visible set is two full source planes and four noncoplanar
points outside their union. As a check, the extra positions are
\(10,30,33,35\) and \(7,11,27,38\), respectively, and their
layer sizes in the remaining planes through the common line
are \(1,3\) and \(2,2\). At the first mask use the fourth
point of line 71, with visible size three. At the second, the
ten singleton lines give 30 singleton incidences among fourteen
new points, requiring some point with at least three singleton
parts. The complete counts are:
\begin{center}
\begin{tabular}{r r r r r r}\toprule
Mask & Outer & Qualifying & Originals & Tested & First covers\\\midrule
137482218327 & 39,684 & 21,083 & 1 & 5,403 & 54,704,986\\
26048868699 & 43,925 & 80,175 & 2 & 5,247 & 155,517,869\\\bottomrule
\end{tabular}
\end{center}
The generation and independent counting agree, including the coverage
of qualifying signatures by valid relabelings. Every one of these
10,650 first domains is nonempty and all first covers fail further
anchors. On the second mask the rule for the witness indexed 5130
required a completed higher-budget run. Its 238,336 first covers
decline to 4,568, 83, 3 and zero. A second implementation starts with the same insertion signatures
and independently reconstructs the partition menus and checks the
cover exclusions for all \(138{,}423+10{,}650=149{,}073\) inputs.
On the last two masks it uses the same first anchor except in six
cases on the first mask. Wherever these anchors agree, so do the
first-domain sizes and all subsequent rejection counts. The alternative
first anchors on that mask yield a total of 54,827,436 first covers.
These replays check the exclusions for the supplied signatures.
Completeness of the signatures is a separate step.

This proves the bound of 25 with a whole source plane. Equivalently,
given \(V\) and a projective identification of its points with the
directions in \(\F^3\), at most twelve free points can be assigned
distinct affine labels with each pair's difference direction equal
to the point of \(V\) on its joining line. An embedding gives
such labels by taking the whole source plane at infinity. Conversely
the pair rule identifies the joins containing an ideal point, and
three labeled free points are collinear exactly when the two
directions from one of them agree. Triples with two ideal points
are handled by freeness, and triples with three by the subplane.
This establishes the equivalence.

\section{The twenty-seven-point census and subplane intersections}
\label{sec:27census}
At size 27, the unrestricted bound excludes restoration. The
whole-plane result excludes the 127 masks with a visible full plane.
Of the other masks, 667 have a zero coordinate and 436 have repeated
opposition. Among 195 paired cases switching one pair gives 1,409
nonordinary labeled tables on 29 positions, with possible redundant
labels. Their ordinary tables would restore two points. Use rows of
at most thirteen parts, retaining all nonsingleton names and as many
unique singleton names as fit within 128. Of these tables 328 have
an empty first domain, and all 2,335,583 first covers in the others
are excluded by further anchors. Cover regeneration checks these
tables separately and does not rely on the whole-plane hypothesis.

\subsection{A source plane with twelve visible points}
Forty of the eighty unpaired masks have a plane with exactly one
omission. In each, choose a deleted \(x\) satisfying the sum
condition of Section~\ref{sec:tangency} with at least four triple
traces in \(F_x\). The same moment calculation applies at size 27.
Six sevens would need at least \(27-13+4=18\) pairs, and two
tens permit at most one triple. With one ten \(P\) and three
sevens \(Q_i\), at most four triples can occur. This excludes
sixteen masks with five or more. In the other 24 masks the four
triples are \(g=Q_1Q_2Q_3\) and the three lines \(PQ_i\).
The trace counts at sizes \(0,1,2,3\) are \((0,3,6,4)\)
or \((1,1,7,4)\). All 117 \(\mathcal C\)-lines have nonempty
traces. Each double trace of \(F_x\) uses \(P\). Place singletons
at high points subject to degrees, and choose three
\(\mathcal C\)-lines at \(P\) and six at each \(Q_i\) to
partition the remaining visible positions there. A single name
cannot be used twice. This gives 216 placements.

The further seven points on \(g\) and eight on \(PQ_1\) all have
multiplicity four in \(\mathcal B\), since the visible triple uses
all tangencies on each line. At every such point there are nine
\(\mathcal C\)-lines. The three \(\mathcal C\)-lines at \(P\)
meet the three visible positions of \(g\) separately. The further
points of \(g\) are its intersections with the seven
\(\mathcal B\)-lines through \(P\) other than \(PQ_i\).
These are seven doubles, or six doubles and a singleton or empty
trace. No other \(F_x\)-line can cover additional positions
there: every other nonempty trace lies on \(g\), on some \(PQ_i\),
or at a seven. The seven further rows on \(g\) must cover
the seven choices and the 63 \(\mathcal C\)-names at those points exactly once. There are
\(117-3\cdot12-3\cdot6=63\) such names.
The eight further rows on \(PQ_1\) meet neither \(P\) nor
\(Q_1\). Off the anchor they may use singletons at \(Q_2,Q_3\)
and require each such singleton and the remaining
\(117-3\cdot12-3-6=72\) \(\mathcal C\)-names once. Their exterior points are distinct from
those used on \(g\). Rows across the two sets cannot share two
\(\mathcal C\)-names, including when the full lists coincide.
Of the 216 placements, 55 have no first cover and the other 161
fail compatibility at \(PQ_1\). This excludes twelve coplanar
points at size 27.

\subsection{The surviving masks}
Among the other forty unpaired masks, one is the complement of
a whole plane, excluded by Lemma~\ref{lem:affine}. Ten have two
complete grids with two visible points of their base line. The
quadrangle witnesses and the switches of Section~\ref{sec:grid}
apply with seven points off the two grids and base. Here are the
witnesses, using the same three- and four-point tests as before.
Mask 4311759295 contributes two distinct bases. We include the
witness for each base used to generate the collinear cases.
\begin{center}
\begin{tabular}{rrl}\toprule
Deleted mask & Base mask & Witness \\\midrule
59263 & 7169 & 28, 29, 34 \\
2927763735 & 1145044996 & 12, 21, 35, 39 \\
3061981463 & 1145044996 & 12, 21, 35, 39 \\
4311759295 & 1352 & 18, 20, 28 \\
4311759295 & 4674 & 16, 19, 38 \\
70330148127 & 7169 & 5, 6, 9 \\
104689853727 & 7169 & 5, 6, 9 \\
137457969047 & 2244 & 29, 25, 32 \\
274928464151 & 1146884 & 33, 29, 34 \\
584728060191 & 1145044996 & 24, 25, 28 \\
584744837399 & 1145044996 & 27, 25, 28 \\\bottomrule
\end{tabular}
\end{center}
In the collinear case adjoining the centers gives 29 points meeting
every secant. Eleven base lines produce 124 tables. Seventy-five
have no first cover, and the other 1,513,292 first covers fail
further anchors. This leaves 29 masks, of which two more fail a
tangency test.

For masks 343882738459 and 209871167 use \(x=4,3\), respectively.
The sum condition holds, and the thirteen \(F_x\)-traces consist
of one empty, nine double and three triple traces. Again only
the profile with \(P\) and three sevens is possible, since six
sevens would need \(9+3\cdot3>15\) pairs, and two tens supply at
most one triple. The sevens cannot be collinear. If their line
is a triple then at least \(2+9\) selected lines would pass through
\(P\), and otherwise at least \(3+8\) would. Each triple now
requires \(P\) and a seven, since a line missing \(P\) contains
at most two sevens. If two sevens were collinear with \(P\),
only two distinct lines through \(P\) and a seven would be
available for three different triples. Thus the four points form
a quadrangle and the triple lines are precisely the \(PQ_i\). A double off \(P\) must join two
sevens, and two or three doubles must lie on such sides by
the ten-line limit at \(P\). Try all injective assignments
of double traces to the used sides, giving 216 and 504
possibilities. At \(P\), three \(\mathcal C\)-traces must
partition the union of the doubles assigned to sides. At each
seven, six must partition the complement of its triple and
the doubles on its incident sides. For each mask the
\(P\)-test leaves 54 assignments with two doubles and 18 with
three. All fail at one of the sevens. Thus the remaining source
masks are:
\[
 \begin{gathered}
 159605143,\ 209871287,\ 310438175,\ 327311671,\ 2764185887,\ 3032621335,\\
 3267502367,\ 4311757311,\ 4311759327,\ 9806438807,\ 17255653727,\\
 17255653847,\ 17792524631,\ 25786835223,\ 34670272823,\ 34670666039,\\
 51590096151,\ 51850010935,\ 58032414999,\ 68761969015,\ 68765754167,\\
 155231330591,\ 275062743351,\ 554126307615,\ 584425955639,\\
 721571833111,\ 910583423255 .
 \end{gathered}
\]

\subsection{Excluding twenty-seven points in a maximal four-arc}
\label{sec:arc27}
First we justify the availability of a four-point anchor here and
in the 26-point search below. Suppose that the \(j=13\) or \(14\)
deleted points \(X\) meet every source line. If \(X\) contains
a whole plane, then for \(j=13\) the visible space is the excluded
affine geometry. For \(j=14\) the extra point is a zero coordinate
of \(C_X\), by evaluating the square of the equation of that plane.
Such a mask is removed before the search. Otherwise each plane
contains a visible point. Its nine lines outside the plane must each
contain a different deleted point outside. Thus the plane sizes
\(k_H=|H\cap X|\) satisfy \(k_H\le j-9\). But
\[
 \sum_H k_H=13j,\qquad \sum_H k_H(k_H-1)=4j(j-1).
\]
For \(j=13\) the second sum exceeds three times the first. For
\(j=14\) equality with four times the first forces every nonzero
\(k_H=5\), impossible since \(5\nmid 182\). Thus a full visible
line exists. Inserting centers cannot remove it. Throughout the
arc searches we take only four-point traces as anchors, including
all later compatibility tests.

Suppose a 27-point image lies in a maximal four-arc. The number
of secants missing the image is \(m=130-B\), where \(B\)
counts lines meeting it by including its nontrivial traces and
singleton multiplicities. Use rows with between \(10-m\) and
ten parts, retaining all nontrivial names and unique singleton
names within the bit-set capacity. Every four-point anchor
requires nine rows. The 27 masks give 2,219,760 first covers,
all excluded by later anchors. Both implementations check this
family. In particular a 27-point embedding in a maximal
four-arc is impossible, the input needed for the sharper
26-point calculation below.

\subsection{Intersection with a target subplane}\label{sec:target}
Suppose at least ten image points lie in an order-three subplane
\(V\). They contain a whole line, as three omitted points
cannot meet all thirteen lines of \(V\). Take the preimage of
that line and of one visible subplane point off it. The source
plane \(H\) they span contains all visible preimages from
\(V\): the join from the chosen point to any other position off
the line meets the full line in \(V\), hence gives the source
incidence. Conversely, for a visible point of \(H\) not among
those preimages, at least two lines through it in \(H\) contain
two or more visible preimages each, since the four lines must
cover at least ten of them and any one such line covers at
most three. Its image is on two distinct subplane lines and
therefore lies in \(V\). Thus the visible part of \(H\) is exactly
the preimage of \(V\).

If every extended line of \(V\) contains two visible points,
every other image is free. This places the whole image in the
four-arc of \(V\) and its free points, impossible at size 27.
The only remaining case has ten visible points and three
omissions on one line \(M\) of \(V\). The sole visible point on
\(M\) is \(A\), and the other nine form a grid. There is no
trace of size two on these ten points, so the omissions in
\(H\) must also be collinear. In each plane the sole visible
point of the deficient line lies on three full lines, whereas
each grid point lies on one. This identifies the source line
\(L\) with sole visible point mapping to \(A\).

All images of source points off \(H\) miss the twelve grid
lines. If some such point maps to \(M\), all the points in
its layer (one of the other planes through \(L\), off \(L\))
must do so. A join to another of that layer's visible points
misses the grid and contains two points of type zero in the
grid count of Section~\ref{sec:grid}. It therefore carries a
center. The given image point is on \(M\) away from the
centers, so the joining line is \(M\). In particular the
layer plus the preimage of \(A\) is collinear. Some layer must
lie on \(M\), or all images lie in the four-arc.

Thus we test whether some nonempty layer off \(H\) has all its
visible points on a single source line with the preimage of \(A\).
A singleton layer would pass. Two nonempty layers cannot both map
to \(M\), since one point from each and the preimage of \(A\)
would be noncollinear in the source.
The coordinate test checks 54 mask-plane choices. Only
4311759327 passes the layer requirement. The viable base and
layer pairs up to interchanging the full grids are
\[
 (113,\{9,10\}),\qquad (1352,\{5,9\}),\qquad (4674,\{5,10\}).
\]
In all three the layer sizes away from the base are \(9,9,6,2\),
and the indicated layer of two is the only possible layer on
\(M\). Remove that layer and adjoin the three missing centers.
The resulting 28 points are in the arc and contain the
subplane. Every retained point \(p\) outside the base grid and
\(A\) is free relative to \(V\). Indeed it lies on none of the
twelve grid lines, and its layer has too many points to lie on \(M\).
Its thirteen lines therefore join it to the thirteen points of \(V\)
separately. Nine joins meet the base grid and one meets \(A\).
The remaining three join \(p\) to three different missing centers.
Two retained off-base points in different layers have a join meeting
the base grid. Within a layer they either join through \(A\) or
determine one of the traces to be colored. In particular an unused
color at \(p\) gives exactly a pair consisting of \(p\) and that
center, with no other visible points. On each full grid the three
remaining parallel classes are each monochromatic. In fact two lines
of different classes meet visibly and must have different colors,
so the three classes have disjoint nonempty color sets. A common
permutation of the three new centers makes the assignment on either
full grid the fixed one. This explains why choosing the other grid as
base gives the same list up to relabeling. The layer counts after
fixing the first by global renaming are \(1,6,6,1\).
The 108 tables have full subplanes, so outside rows have
ten parts. All 2,229,654 first covers fail at later anchors.
This proves the target bound of nine at size 27.

\section{The bound inside a maximal four-arc}\label{sec:arc26}
Let \(K\) be any maximal four-arc of \(\Pi\) and suppose \(S\)
has 26 points in \(K\). Match all 130 source lines to the
130 secants, matching singleton traces by visible endpoint and
then assigning empty traces to the remaining secants. Every
ambient point on twelve assigned lines belongs to \(K\), since
an outside point has just ten secants. Therefore restoration
in Lemma~\ref{lem:pencils} stays inside \(K\), where 27 points
have been excluded in Section~\ref{sec:arc27}. The same
observation puts both centers of every opposite pair in \(K\).

Of 2,659 masks for fourteen deletions, eliminate the 127 with a
visible full plane by Section~\ref{sec:fullplane}, 650 for a zero
coordinate, and 493 for repeated opposition. Of the remaining
masks, 889 admit an opposite pair. Insert its two centers and
enumerate the component switches modulo interchanging centers.
Keep the degree and pair tests. The ordinary table would restore
two points inside the arc. This yields 6,659 labeled tables on
28 visible positions. A second generator checks their coverage
by splitting the noncommon lines into two direct partitions
of the visible complement of their common trace, with empty
lines allowed to fill the pencil. For the 500 masks without
opposition, use the original 26-point tables.

At both sizes a point outside \(K\) gives a partition with at
least \(10-m\) and at most ten nonempty parts, where \(m\) counts
the secants with empty traces. Generate every such partition
and name the nontrivial traces and unique singleton traces
up to 128 names. Each four-point anchor needs nine rows.
Share at most one name across distinct exterior rows, allowing
equal rows for the same point. The 6,659 paired tables give
5,021 empty first domains and 6,441,834 first covers. The 500
unpaired tables give 61,380,800 first covers and no empty domains.
In the paired tables and in 497 unpaired cases each first cover
fails compatibility with at least one later anchor.

Three unpaired cases have first covers for which every other
anchor tested against the first separately still has a
compatible cover. For each such first cover \(R\), choose a
second anchor with an exhaustively enumerated domain of
resolutions compatible with \(R\). For every member \(R'\)
of that domain, require each further anchor to admit a
resolution compatible with both \(R\) and \(R'\). Choosing the
second anchor after fixing \(R\) is valid: in a hypothetical
embedding the actual compatible resolution at the chosen
anchor is in its complete domain. A truncated domain
cannot serve this role. Likewise a limited existence search
cannot exclude a candidate unless it establishes nonexistence.
\begin{center}
\begin{tabular}{rrr}\toprule
Deleted mask & First covers & Survive separate tests\\\midrule
4311759359 & 851,660 & 2\\
59391 & 1,040,490 & 39\\
4311759807 & 532,230 & 108\\\bottomrule
\end{tabular}
\end{center}
Of the 149 remaining \(R\), 125 allow one choice of \(R'\), 21
allow two and three allow three. All 176 pairs fail a further
anchor. Thus no 26-point image lies in a maximal four-arc.
Since inducedness is hereditary, this proves the bound of
25 for all subsets of such an arc. In particular any
27-point image has at least two points outside each maximal
four-arc.

If a 26-point image meets an order-three subplane in eleven
or more points, the full-line argument of Section~\ref{sec:target}
identifies the visible subplane portion with a source plane cut.
Every extended subplane line contains at least two visible points,
because at most two of the thirteen subplane points are omitted.
Thus every remaining image point is free and all 26 lie in the
associated maximal four-arc, a contradiction. This establishes
the last assertion of Theorem~\ref{thm:main}.

\paragraph{Contributions.}
Jack Koch initiated and directed the research. AI agents developed
the geometric reductions, proof text, enumeration programs and
cross-checks, and drafted this article. The proof is computer-assisted.
The companion contains Lean checks of auxiliary incidence arguments
and arithmetic. The full theorem has no Lean formalization.

\appendix
\section{Alternative check of the affine input}\label{app:affine}
This appendix describes an alternative verification of Tomar's
class-cover theorem \cite[Theorem 5.3]{tomar}, the input used in
Lemma~\ref{lem:affine}. A class is a partition of \(\AG(3,3)\)
into nine lines. A class cover would use every disjoint line pair
together exactly once. There are 117 lines and each has 80
disjoint partners, so each line occurs in ten classes and there
are 130 classes. Distinct classes share at most one line. A
maximal three-arc with this affine geometry would induce the
class cover at its exterior points. For the distinction between
local resolution tests and full class covers in Steiner triple systems,
see Song \cite{song}.

Choose a plane of directions and split the affine space into
three parallel layers. A class of type \(a\) contains \(a\)
internal lines in each layer and \(9-3a\) crossing lines. The
internal lines in a layer are parallel. If there are \(t\)
type-three classes, they use \(t\) distinct directions per
layer. With \(k=4-t\), each of the \(k\) remaining directions
provides three pairs of parallel internal lines, covered by
\(3k\) type-two classes. Record the two internal directions
of one such class in any two layers. No pair of directions can
repeat, since two pairs from three parallel lines share a line
in each layer. Hence \(3k\le k^2\), or \(t\in\{0,1,4\}\).
In affine coordinates \((i,x)\) the crossing lines use triples
with \(x+y+z=0\) in \(\F^2\). For a type-two class the
leftover line in each layer has a single direction. If two
agree, the third also agrees and the three crossing lines are
parallel. Indeed the permutations in a common direction are
affine on \(\F\), and a reversal would make \(z\) constant.
If the three directions differ, the crossing lines cannot
have a parallel pair. For \(t=1\) all ordered pairs of the
three split directions appear between any two layers. The
split direction sets then agree in all three layers: a
direction split in two is split in the third, and the omitted
directions cannot be all distinct or occur once and twice.
The sole type-three class is therefore aligned, meaning all
its lines have one direction.

Two finite checks finish the argument. If a layering has four
type-three classes, all four must be aligned. Also, no cover can
contain all thirteen parallel classes. Given these checks,
every type-three class in every layering is aligned. A type-two
class with equal internal directions in all layers would use
six lines of one direction and three of another, and be a
nonaligned type-three class for the plane spanned by the two.
This also excludes \(t=1\), since the equal split directions
occur there. If all thirteen layerings had \(t=0\), there
would be \(13\cdot12=156\) type-two incidences. Each class
is type two at most once, since its only parallel pairs are
one per layer in its three internal directions, all having the
original layer plane direction. With 130 total classes this
is impossible. Some layering thus has \(t=4\). Every other
layering shares a direction with it and hence has a type-three
class, forcing \(t=4\) everywhere. All thirteen parallel
classes occur, contradicting the second check.

For the first check name the four special classes by their
directions in layer zero. The two permutations in the other
layers give \(24^2\) possibilities, or fifteen representatives
under layer permutation and the simultaneous linear action
permuting the four directions. In all fourteen nonaligned
representatives a further class using any internal line must
be type one, since the special classes already cover the
parallel internal pairs. Enumerate these classes by choosing
one internal line per layer, then covering the other six
points per layer by crossing lines, recursively taking the
first uncovered point in layer zero. There are 14,580 classes
before testing compatibility with the four fixed classes.
At a chosen internal line enumerate all resolutions of its
72 remaining partners into nine classes through that line.
Compatibility of two classes requires equality or at most
one shared line. The recorded tests at further anchors
exclude every first resolution in the fourteen cases.
For the second check use the aligned choice with all thirteen
parallel classes fixed. Every additional class must have
nine distinct directions. This gives 7,776 available
type-one classes, and 648 through the first anchor.
The 63,666 first resolutions decline through
\(2286,126,126,54,0\) at successive other anchors.
The computation and an alternate implementation are in
\path{verify/s72-affine} and \path{verify/s72-affine-alt}.

\section{Verification guide}\label{sec:verify}
The \href{https://github.com/jbkjr/order12-configurations/releases/tag/v1.0.0}{verification release, version 1.0.0}
contains the code and data accompanying this article. Download
\path{order12-configurations-proofs.zip} and extract it in an empty
directory. Table~\ref{tab:dependency} lists the computational stages.
Directory names in the table are relative to \path{proof/verify/}.
The finite
assertions require the enumerations in the table, in addition to the
geometric reductions in the article.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.40\linewidth}>{\raggedright\arraybackslash}p{.54\linewidth}@{}}
\toprule
Stage in this article & Replay directories \\\midrule
Affine input and cap reconstruction & \path{s72-affine}, \path{s72-affine-alt}, \path{s72-cap10-alt} \\
Thirty and twenty-nine points & \path{s72-deletion}, \path{s72-two30}, \path{s72-29}, \path{s72-29-dual-alt} \\
Twenty-eight point census & \path{s72-28}, \path{s72-tangent-alt} \\
Forced arc completions & \path{s72-arc28}, \path{s72-twoarc}, \path{s72-twoarc-alt} \\
Grid and six-anchor exclusions & \path{s72-centers28}, \path{s72-axis28}, \path{s72-ruling}, \path{s72-ruling-alt} \\
Whole-plane cases & \path{s72-27}, \path{s72-26}, \path{s72-inner26}, \path{s72-joint26} \\
Twenty-seven point census & \path{s72-unrestricted27}, \path{s72-unrestricted27-alt} \\
Arc at 27 and subplane intersection & \path{s72-planes27}, \path{s72-planes27-alt} \\
Arc at 26 & \path{s72-arc26}, \path{s72-arc26-alt}, \path{s72-arc26-cross} \\
\bottomrule
\end{tabular}
\caption{Arithmetic and finite-search dependencies.}\label{tab:dependency}
\end{table}

With a fresh extraction, run \texttt{shasum -a 256 -c SHA256SUMS}
from the top directory, then enter \path{proof/}. The driver uses
C++20 with unsigned 128-bit integer support, Python 3.11 or newer
via \path{uv}, standard shell tools and, for the subset census,
nauty. Keep assertions enabled. Set \path{NAUTY_PREFIX} when the
installation differs from the default \path{/opt/homebrew}.
The optional Lean checks require a preconfigured Lean/Mathlib 4.37
installation. The following covers the complete computational chain
with the auxiliary Lean step disabled:
\begin{verbatim}
CHECK_LEAN=0 sh check.sh full
\end{verbatim}
Allow several hours for this mode. The entire chain was previously
checked in stages. The following entry points help check particular
parts without rerunning the complete chain.
\begin{description}
\item[\texttt{last}] Replays the final one-direction and skew-line
exclusions. The two raw skew-line solvers independently produce all
six counts of Section~\ref{sec:last28}.
\item[\texttt{near}, \texttt{paired}, \texttt{extra}]
Replay the 27-point census, its independent 1,533-table check,
the two additional tangency exclusions and the sealed first-domain
comparisons on the 5,247-input whole-plane mask. The last mode also
runs the auxiliary quadrangle check if Lean is enabled.
\item[\texttt{final}] Regenerates the whole-plane inputs and replays all
10,650 final exclusions. The \texttt{spot} mode regenerates the
inputs, checks coverage and runs nine sample exclusions only.
\item[\texttt{arc}] Replays both cover implementations for the 27
ordinary arc tables and the 108 target-subplane completions.
The \texttt{input} mode checks the inputs and compares stored
verdicts without rerunning those searches.
\item[\texttt{arc26}, \texttt{independent}] Recompute the 7,159
primary and separately implemented arc exclusions, respectively.
For the three masks requiring the joint test, retain every first
cover at which only the separate tests succeed, and check the entire
selected second-anchor domain. The \texttt{arc26-audit} and
\texttt{independent-audit} modes verify regenerated input tables and
check records without rerunning all cover searches.
\end{description}
In the top directory the supplemental script \texttt{coordinates.py} recomputes the
small census, the eleven grid witnesses, the tetrahedron change of
coordinates and the 54 layer tests. Two further checks accompany
the proof directory. In the top
directory, \texttt{sh orbits.sh} checks the stabilizers and orbit
counts. In \path{whole-plane}, run \texttt{python3 -B replay.py records}
to audit the independent records for all thirteen whole-plane masks.
Use \texttt{sample} in place of \texttt{records} for a live test or
\texttt{full} to repeat those searches. The independent run
visited 217,234,131 first covers in all. The totals in the main text
use the first anchors of the primary search unless specified.

The driver in \path{proof/} takes the listed stage names as arguments, as in \texttt{sh check.sh arc26}. Some early stages have independent input
checks or spot searches rather than independent replays of every
cover computation. For example, independent orbit coverage at
size twelve does not itself verify every subsequent reduction to
the 181 tables. The integer price verifier checks
both enumeration and arithmetic for each of its four input masks.

For the 26-point arc theorem the primary replay has 6,652 ordinary,
497 dense, seven adaptive and three joint records. The independent
branch for 500 masks reproduces all 61,380,800 first covers, the
149 residual first covers and the final exclusion. The independent
branch for 6,659 switched tables agrees on all 6,441,834 first
covers and all 5,021 empty first domains. The coverage of the
geometry and the validity of the searches are distinct checks.
A complete first-domain enumeration alone does not exclude an
embedding. A record audit detects omissions and inconsistent
counts, but a rerun of the designated search is needed to
reproduce the exclusion. No search limit supplies a rejection in
the stated proofs.

\end{document}